\documentclass{amsart}
\usepackage[a4paper,top=2cm,bottom=2cm,left=3cm,right=3cm,centering,marginparwidth=3.5cm,marginparsep=.2cm,heightrounded]{geometry}
\usepackage{amsmath,amssymb}
\usepackage[hidelinks]{hyperref}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\adj}{\operatorname{adj}}

\title[Relative Frobenius positions]{Relative Frobenius positions on cyclic torsion of an elliptic curve}
\author{Lucas Duchet-Annez}
\thanks{ORCID: \href{https://orcid.org/0009-0000-3038-308X}{0009-0000-3038-308X}}

\hypersetup{pdftitle={Relative Frobenius positions on cyclic torsion of an elliptic curve},pdfauthor={Lucas Duchet-Annez}}
\begin{document}

\begin{abstract}
Let \(E:y^2=x(x-1)(x+3)\). We classify the simultaneous conjugacy
classes of pairs of Frobenius representatives at \(5\) and \(13\) on
\(E[3^n]\) by a mixed trace. There is a unique relative class at each
level for which the mixed transformation acts as an involution on the
cyclic subgroups of order \(3^n\). This minimum-order prescription need
not be coherent: for the primes \(5,7,29\) every pair admits such an
involution over \(\Z_3\), but the three conditions cannot hold
simultaneously even modulo \(3\). A determinant pairing gives an
obstruction for any four distinct primes of good reduction at least \(5\), for any
elliptic curve over \(\Q\). Finally, for the pair \(5,13\), the
trace-zero prescription is realizable on the integral Tate modules at
every odd coefficient prime away from \(5,13,47\), but not even over
\(\Q_{47}\).
\end{abstract}

\maketitle
\tableofcontents

\section{Introduction}

For an elliptic curve over \(\Q\), arithmetic Frobenius at a good prime
\(p\ne\ell\) gives a conjugacy class on the \(\ell\)-adic Tate module, not
a matrix in a distinguished basis. Two such classes determine the
individual traces but generally do not determine the trace of the
product of one representative with the inverse of the other. The
cyclic subgroups of order \(\ell^n\) make one possible comparison rule
particularly simple: choose representatives so that their mixed
permutation has least possible order. We ask whether this rule is
unique, whether it is coherent on triples, and whether it is
independent of \(\ell\).

Write \(R_n=\Z/3^n\Z\) and \(E:y^2=x(x-1)(x+3)\), the curve \(24\mathrm{a}1\)
\cite{LMFDB}. A \emph{relative position} at a pair of primes is a
simultaneous \(\GL_2(R_n)\)-conjugacy class of two matrices, each in its
prescribed Frobenius conjugacy class. We use \emph{coherent} for a
collection of pairwise positions realized by one tuple of
representatives in a common Tate module.

\begin{theorem}\label{thm:main}
For \(p=5\) and \(q=13\), the invariant
\(t=\tr(A_pA_q^{-1})\) identifies the relative positions over \(R_n\) with
the elements \(t\in R_n\) whose reduction modulo \(3\) is \(0\) or \(1\).
Every position is attained by choices of arithmetic Frobenius.
The unique minimum-order position is \(t=0\): its mixed permutation is
an involution and fixes exactly two cyclic subgroups of order \(3^n\).
The trace-zero positions are compatible as \(n\) varies.
\end{theorem}

For \(5,13,29\) this involution condition is coherent in exactly two
relative positions over \(\Z_3\). For \(5,7,29\) it is not coherent, even
though each of the three pairs separately attains order two at every
level. At the pair \(5,13\), the failure at coefficient prime \(47\) is
a different obstruction: it occurs already for matrices over
\(\Q_{47}\) with the two prescribed characteristic polynomials, without
any reference to Galois images.

There is a uniform limit on coherence. For every elliptic curve over
\(\Q\), at most three distinct good primes at least \(5\) can be
compared in this way over a common \(\Q_\ell\)
(Proposition~\ref{pr:four}). The successful triple therefore attains
the bound. For pairs, Lemma~\ref{lem:norm} gives a quadratic equation
over the coefficient field that explains the exceptional prime \(47\).

The invariant in Theorem~\ref{thm:main} is an integral version of the
classical Fricke--Vogt trace coordinate \cite[Section~2.2]{Goldman}. The
arithmetic example imposes an extra order condition; it does not
recover an unspecified comparison between decomposition groups.

\section{Frobenius classes and the residual image}\label{sec:classes}

We take arithmetic Frobenius on the covariant Tate module \(T_\ell E\)
and write \(a_p=p+1-\#E(\F_p)\), so its characteristic polynomial is
\(X^2-a_pX+p\) \cite[Chs.~III and V]{Silverman}. At \(p=5,7,13,29\)
the counts are as follows. The middle columns count the nonzero squares,
zeros and nonsquares among the values of \(x(x-1)(x+3)\), with
multiplicity.
\[
\begin{array}{c|rrr|r|r}
 p & \text{squares} & \text{zeros} & \text{nonsquares} & \#E(\F_p) & a_p\\ \hline
 5  & 2 & 3 & 0  & 8  & -2\\
 7  & 2 & 3 & 2  & 8  & 0\\
 13 & 6 & 3 & 4  & 16 & -2\\
 29 &10 & 3 &16  & 24 & 6
\end{array}
\]
At \(p=5,7,29\) the characteristic polynomial has distinct roots over
\(\overline{\F}_3\). At \(p=13\) the repeated root is \(-1\) modulo \(3\).
If Frobenius were scalar on \(E[3]\), all of \(E[3]\) would be rational
over \(\F_{13^2}\), contrary to
\(\#E(\F_{13^2})=(13+1)^2-a_{13}^2=192\). Thus each Frobenius is
nonscalar modulo \(3\). Any matrix over \(\Z_3\) or \(R_n\) with
nonscalar reduction admits a cyclic basis: lift a vector \(v\) for which
\(v,\bar A v\) are independent. In particular it is conjugate to the
companion matrix for its characteristic polynomial.

\begin{lemma}\label{lem:image}
The image of \(G_{\Q}=\operatorname{Gal}(\overline{\Q}/\Q)\) on \(T_3E\)
is \(\GL_2(\Z_3)\).
\end{lemma}

\begin{proof}
The projective residual image acts on the four lines of \(E[3]\),
and \(\PGL_2(\F_3)\simeq S_4\), since the action is faithful and both
groups have order \(24\). Frobenius at \(5\) has projective order four:
its nonscalar square has trace zero, by Cayley--Hamilton. At \(13\)
the nontrivial unipotent projective class has order three. The projective
image therefore has order divisible by \(12\), and cannot be the
index-two subgroup \(A_4\), since it contains a four-cycle. The fourth
power of the companion matrix of \(X^2+2X+5\) is \(-I\) modulo \(3\),
so the residual image contains the scalar kernel as well.

For the next congruence layer use the exact companion matrix
\(A=\left(\begin{smallmatrix}0&-5\\1&-2\end{smallmatrix}\right)\), after
conjugating the image. Then
\[
 X=(A^8-I)/3\bmod 3=\begin{pmatrix}2&1\\1&0\end{pmatrix}.
\]
The following conjugates, written by rows as four-tuples, form a basis
of \(M_2(\F_3)\):
\[
 (0,1,1,2),\quad (2,1,1,0),\quad (1,1,2,1),\quad (0,2,2,2).
\]
Conjugating matrices for these are, respectively,
\((0,1,1,0),(0,1,1,1),(0,1,1,2),(0,1,2,0)\), in the same notation.
Thus the first congruence kernel is full modulo \(9\).
If \(Y\in M_2(\Z_3)\) and \(k\ge1\), then
\((I+3^kY)^3\equiv I+3^{k+1}Y\pmod{3^{k+2}}\).
The congruence kernel is therefore full on every successive layer.
The image is closed, hence it is all of \(\GL_2(\Z_3)\).
\end{proof}

Changing the place over a good prime conjugates its Frobenius class.
By Lemma~\ref{lem:image}, any prescribed independent conjugations on \(T_3E\)
are induced by elements of \(G_{\Q}\). This does not distinguish any
one of the resulting places or lifts.

\section{Classification of the pair at \texorpdfstring{\(5,13\)}{5, 13}}

Fix \(A=A_5\) in companion form. Put \(B=A_{13}\) and
\(\delta=\det(A B^{-1})=5/13\).
Modulo \(3\), \(A\) is \((0,1,1,1)\) in row notation. The possible
\(B\) have trace and determinant \(1\) and are nonscalar. Solving these
two equations gives the following table:
\[
\begin{array}{c|l}
 \tr(AB^{-1}) & B\\\hline
0 &(0,1,2,1),\ (0,2,1,1),\ (2,0,2,2),\ (2,2,0,2)\\
1 &(1,1,2,0),\ (1,2,1,0),\ (2,0,1,2),\ (2,1,0,2).
\end{array}
\]
Every such pair generates \(\GL_2(\F_3)\): its projective image contains a
four-cycle and a three-cycle, and \(A^4=-I\), as in Lemma~\ref{lem:image}.
In particular the two matrices do not commute.

For each \(k\ge1\), conjugating \(B\) by \(I+3^kH\) changes the trace
modulo \(3^{k+1}\) by
\[
 3^k\tr\big((B^{-1}A-AB^{-1})H\big).
\]
The linear functional modulo \(3\) is nonzero, since the trace pairing
on \(M_2(\F_3)\) is perfect. It follows that every lift of either
residual value is attained, at finite levels and over \(\Z_3\).

For uniqueness, \(I,A,B,AB\) span an algebra, by Cayley--Hamilton and
the polarized identity
\begin{equation}\label{eq:polar-CH}
 BA=-AB+\tr(A)B+\tr(B)A+
          \big(\tr(AB)-\tr(A)\tr(B)\big)I .
\end{equation}
Over \(\F_3\) the algebra contains the entire residual group, whose
linear span is \(M_2(\F_3)\) (subtract the identity from elementary
unipotent and suitable diagonal matrices). Thus these four elements
are a basis, also over \(R_n\) and \(\Z_3\).
Their multiplication table is determined by the two individual
characteristic polynomials and by
\(\tr(AB)=\tr(A)\tr(B)-\det(B)t\).
Pairs with the same table determine an algebra automorphism taking one
pair to the other. Such an automorphism is inner over each of these
local rings: the images of the two diagonal matrix units split the free
module into two isomorphic rank-one summands, and the off-diagonal
units identify bases of the two summands. This proves classification.

We identify the set of cyclic subgroups of order \(3^n\) with the
rank-one direct summands of \(R_n^2\), that is, \(\PP^1(R_n)\).
A matrix acting trivially on these lines is scalar: fix the axes and
their sum. The determinant \(\delta\) is a nonsquare modulo \(3\), so
\(M=AB^{-1}\) is not scalar even modulo \(3\).
By \(M^2=tM-\delta I\), its square is scalar precisely when \(t=0\)
in \(R_n\). In fact \(I,M\) are linearly independent modulo \(3\),
and are part of a basis over \(R_n\). At \(t=0\) the two roots of
\(X^2+\delta\) are distinct modulo \(3\) and lift to \(R_n\). The
corresponding rank-one eigensummands are the only fixed lines, since
a fixed line has a primitive eigenvector. This proves
Theorem~\ref{thm:main}.

\begin{remark}
The geometric sets and their transition maps do not force the
minimum-order rule. The different rule that the mixed permutation have
order four at every level is attained by exactly one other position
over \(\Z_3\). Indeed \(\tr(M^2)=t^2-2\delta\). If \(t\) is a unit then
\(M^2\) is nonscalar modulo \(3\), so the condition is
\(t^2=2\delta\); Hensel's lemma gives exactly one root with the
admissible residue \(1\). If \(t\equiv0\bmod3\), the action has order
two rather than four at level \(1\).
\end{remark}

\section{Coherence on triples and an obstruction on quadruples}

Let
\[
  \beta(X,Y)=\tr(X\adj(Y))
\]
be the symmetric polar form of the determinant on \(M_2\). For
invertible \(X,Y\), the vanishing of \(\beta(X,Y)\) is equivalent to
\(\tr(XY^{-1})=0\). For our four primes the projective residual classes
at \(5,7,13,29\) are respectively a four-cycle, a double transposition,
a three-cycle and a transposition. The assertion at \(7\) follows since
its residual polynomial is \(X^2+1\), which is irreducible; at \(29\) it
is \(X^2-1\), which gives two fixed lines. The other classes were
determined in the proof of Lemma~\ref{lem:image}. In particular the
mixed matrix for any two distinct entries is nonscalar modulo \(3\).
Its projective order is two precisely when the corresponding \(\beta\) vanishes.

\begin{proposition}\label{pr:triples}
At \(5,7,29\), each pair separately admits order-two comparison over
\(\Z_3\), but no coherent choice realizes all three even modulo \(3\).
At \(5,13,29\) there are exactly two coherent simultaneous
\(\GL_2(\Z_3)\)-orbits of order-two comparisons.
\end{proposition}

\begin{proof}
For the failed triple write the projective residual permutations as
\(a=(1234)\), \(d\) a double transposition and \(s\) a transposition.
If \(as^{-1}\) is an involution, \(s\) reverses \(a\), so \(s\) is
\((13)\) or \((24)\). If \(ds^{-1}\) is an involution, then \(d\)
commutes with \(s\); the only such double transposition is
\(a^2=(13)(24)\). But \(ad^{-1}=a^3\) has order four.

Each pair has a solution modulo \(3\). Use \(a\) with \((12)(34)\)
for \(5,7\), \(a\) with \((13)\) for \(5,29\), and \((13)(24)\) with
\((13)\) for \(7,29\). Every indicated permutation has a lift to the
corresponding residual linear class, since the residual action is
all of \(S_4\). These pairs have noncommuting linear representatives:
the reversing involutions do not commute with the four-cycle
projectively, and two commuting nonscalar traceless matrices over
\(\F_3\) would be proportional (a nonscalar matrix has centralizer
algebra spanned by itself and the identity). The same trace derivative
as in the preceding section therefore lifts pairwise solutions to
\(\Z_3\).

For the successful triple fix the unique pair \((A,B)\) from
Theorem~\ref{thm:main}. Up to conjugation we may take the reductions
\((0,1,1,1)\) and \((0,1,2,1)\). We impose on \(C=A_{29}\) the four
equations
\[
 \tr(C)=6,\qquad \det(C)=29,\qquad
 \beta(A,C)=\beta(B,C)=0 .
\]
Modulo \(3\), the three linear conditions force \(C=(u,0,u,-u)\)
with \(u\in\F_3\) in row notation; its determinant is \(2\) exactly
when \(u=\pm1\). On that one-dimensional line the determinant
derivative is \(-2u\ne0\). Thus the four equations have independent
differentials at either solution, which lift uniquely over \(\Z_3\) by
successively solving linear systems in the next digit. Each lift lies
in the required integral Frobenius class, by the cyclic-basis argument.
The simultaneous centralizer of \(A,B\) is scalar since they generate
the matrix algebra, so the two solutions are inequivalent.
\end{proof}

\begin{proposition}\label{pr:four}
Let \(E'/\Q\) be any elliptic curve, and let \(p_1,\dots,p_4\ge5\)
be distinct good primes, all different from \(\ell\). There do not
exist representatives of these four Frobenius classes over
\(\Q_\ell\) for which all six mixed projective transformations are
involutions of order exactly two.
\end{proposition}

\begin{proof}
In characteristic zero, a nontrivial projective involution has trace
zero, by Cayley--Hamilton. Hence the representatives \(A_i\) would
form a \(\beta\)-orthogonal basis of \(M_2(\Q_\ell)\), since
\(\beta(A_i,A_i)=2p_i\). Also \(\beta(I,A_i)=a_{p_i}\) and
\(\beta(I,I)=2\). Expressing \(I\) in this basis and computing its
norm gives the rational identity
\[
     \sum_{i=1}^{4}\frac{a_{p_i}^2}{p_i}=4 .
\]
After clearing denominators and reducing modulo \(p_i\), one obtains
\(p_i\mid a_{p_i}\). The Hasse bound implies \(a_{p_i}=0\) for
\(p_i\ge5\), a contradiction.
\end{proof}

\section{The coefficient prime 47}

\begin{lemma}\label{lem:norm}
Let \(K\) be a field of characteristic zero. Prescribe traces
\(2a,2b\) and nonzero determinants \(P,Q\) for two matrices \(A,B\)
over \(K\). Put \(d=a^2-P\ne0\) and \(e=b^2-Q\).
Such matrices with \(\tr(AB^{-1})=0\) exist if and only if
\[
                  x^2-dy^2=e-a^2b^2/d
\]
has a solution in \(K\).
\end{lemma}
\begin{proof}
Write \(A=aI+X\) and \(B=bI+Y\). The traceless parts satisfy
\(X^2=dI,\ Y^2=eI\), and the mixed trace vanishes exactly when
\(\tr(XY)=2ab\). By \eqref{eq:polar-CH} this is equivalent to
\(XZ+ZX=0\) for \(Z=Y-(ab/d)X\), in which case
\(Z^2=(e-a^2b^2/d)I\). Since \(X\) is nonscalar, in a cyclic basis
\[
 X=\begin{pmatrix}0&d\\1&0\end{pmatrix},\qquad
 Z=\begin{pmatrix}x&-dy\\y&-x\end{pmatrix},
\]
where the second matrix ranges over all matrices anticommuting with
the first. Squaring gives the equation. Conversely these matrices
and \(Y=Z+(ab/d)X\) recover the required pair.
\end{proof}

This criterion concerns characteristic polynomials over a field.
To realize a solution on a Tate lattice one must also check integrality
and the prescribed integral conjugacy classes. For \(a=b=-1\),
\(P=5\), \(Q=13\), the equation reads \(x^2+4y^2=-47/4\).
We use rescaled variables below to work over every odd local ring.

\begin{proposition}\label{pr:47}
For \(E\) as above, let \(\ell\) be odd and different from \(5,13\).
If \(\ell\ne47\), the Frobenius classes at \(5\) and \(13\) on
\(T_\ell E\) have representatives with \(\tr(AB^{-1})=0\). They may be
chosen simultaneously at all such \(\ell\) by one choice of Frobenius
lift at each of the two rational primes. If \(\ell=47\), even pairs of
matrices over \(\Q_\ell\) with the required characteristic polynomials
cannot have trace-zero comparison.
\end{proposition}

\begin{proof}
First work over \(\Q_\ell\) and take matrices with the prescribed
polynomials, writing \(A=-I+2J\) and \(B=-I+Y\). Then
\[
 J^2=-I,\qquad Y^2=-12I,\qquad \tr J=\tr Y=0,
 \qquad 13\tr(AB^{-1})=2-2\tr(JY).
\]
For traceless matrices \(X,Y\) one has \(XY+YX=\tr(XY)I\), by
\eqref{eq:polar-CH}. Thus a trace-zero comparison gives
\(Z=2Y+J\) with \(JZ+ZJ=0\) and \(Z^2=-47I\). Take a cyclic
basis for \(J\), so \(J=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)\).
An anticommuting matrix has the form
\(Z=\left(\begin{smallmatrix}x&y\\y&-x\end{smallmatrix}\right)\), and the
equation becomes \(x^2+y^2=-47\). The construction is reversible
by \(Y=(Z-J)/2\).

Since \(-1\) is a nonsquare modulo \(47\), any nonzero sum of two
squares over \(\Q_{47}\) has even valuation: divide by the square of
the common power of \(47\) and at least one summand is a unit.
This excludes \(-47\). At every other odd \(\ell\) the nonzero
residue \(-47\bmod\ell\) is a sum of two squares, by intersecting
the set of squares with the translate of its negative, both of
cardinality \((\ell+1)/2\). With at least one coordinate nonzero
the solution lifts to \(\Z_\ell\) by Hensel's lemma.
The resulting \(A,B\) are nonscalar modulo \(\ell\): \(J\) is
nonscalar, and \(\tr(JY)=1\) rules out scalar \(Y\).
The actual Frobenius matrices are nonscalar at these primes by the
discriminants \(-16,-48\) of their polynomials, with the separate
argument at \(\ell=3\) from Section~\ref{sec:classes}. Hence cyclic bases give the
required integral conjugacies.

For the simultaneous realization, use the published level \(24\)
of the adelic image for this curve \cite{LMFDB}; see \cite{Zywina}
for the computation of adelic images. By the level statement the
image is the full inverse image of its reduction modulo \(24\).
Its projection onto the odd part is therefore the inverse image of
the mod-\(3\) projection, which is full by Lemma~\ref{lem:image}.
For each of \(5,13\), choose a lift of Frobenius and one conjugator
at every allowed odd prime, inserting the identity in the unused
factors. The odd-product surjectivity realizes this tuple by one
Galois element. Conjugating the lift by that element proves the
assertion. The nonexistence at \(47\) is independent of the adelic
image computation.
\end{proof}

\begin{remark}
More generally, prescribing the rational trace \(t\) for this same
pair replaces the right side of the norm equation by
\((1-13t/2)^2-48\): take \(Z=2Y+(1-13t/2)J\). This is a
condition on the chosen position, not on the separate Frobenius
polynomials. For example, taking both companion matrices in a
common basis instead gives \(t=18/13\); it does not minimize the
projective order at \(3\).
\end{remark}

\section{An integral comparison without minimizing order}

Duke and T\'oth \cite[Theorem~1]{DT} construct an integral matrix
representing Frobenius on torsion of level prime to the residue
characteristic. See also Centeleghe and Theisen \cite{CT}
for integral Frobenius in the setting of real multiplication.
Here we choose a basis adapted to the dual involution away from
\(2p\). This choice matters for mixed traces, since independent
changes of basis can alter them. We then use the adelic image of
this particular curve to realize the chosen matrices simultaneously
at the allowed odd primes.

For a good prime \(p\ge5\), let \(\pi_p\) be the \(p\)-power Frobenius
of \(E_{\F_p}\), and use \(\dagger\) for the dual endomorphism. The
rational \(2\)-torsion gives an even trace \(a_p=2m_p\). Thus
\[
 S_p=\pi_p-[m_p], \qquad
 S_p^\dagger=-S_p,\qquad
 S_p^2=-[p-m_p^2].
\]
Write \(b_p\) for the largest positive integer coprime to \(2p\) such
that \(S_p\) is divisible by \(b_p\) in
\(\operatorname{End}_{\F_p}(E_{\F_p})\).
More explicitly, its \(\ell\)-adic exponent for odd \(\ell\ne p\)
is the maximum \(e\) for which \(S_p\) kills \(E[\ell^e]\), since a
map killing this kernel factors uniquely through \([\ell^e]\).
This maximum is finite since \(\ell^{2e}\mid\deg(S_p)=p-m_p^2\).
The coprime conditions combine by primary decomposition of the torsion,
so \(b_p\) itself gives a factorization over \(\F_p\).
Set \(\theta_p=S_p/b_p\) and \(d_p=(p-m_p^2)/b_p^2\).
The ordered pair \(1,\theta_p\) is a basis for the saturation of
\(\Z[\pi_p]\) away from \(2p\) in the endomorphism ring:
if \((u+vS_p)/n\) is an endomorphism with \((n,2p)=1\), its integral
trace \(2u/n\) implies \(n\mid u\). After removing the scalar and
cancelling \(\gcd(v,n)\), the remaining denominator divides \(b_p\).
The converse follows from the construction of \(\theta_p\).
The basis is distinguished as an additive basis: \(\theta_p\) is the
primitive generator of the skew line with the sign determined by \(S_p\).

Multiplication by \(\pi_p\) in this basis has matrix
\begin{equation}\label{eq:integral}
 F_p=\begin{pmatrix}
 m_p&-b_p d_p\\ b_p&m_p
 \end{pmatrix}.
\end{equation}
For an odd \(\ell\ne p\), \(\theta_p\) acts nonscalarly on \(E[\ell]\).
Indeed its trace is zero, so a scalar reduction would be zero;
this would contradict maximality of \(b_p\).
Hence a cyclic basis for \(\theta_p\) identifies the action of
\(\pi_p\) on \(T_\ell E\) with \eqref{eq:integral}. Using the
odd-product surjectivity in the proof of Proposition~\ref{pr:47}, for each \(p\)
one can choose a single arithmetic Frobenius lift realizing
\eqref{eq:integral} at all odd \(\ell\ne p\) in one fixed adelic
basis. In particular any word in the chosen matrices and their
inverses has a rational trace giving the selected trace at every
odd coefficient prime not occurring in the word.

For \(5,13\), one has \(m_5=m_{13}=-1\), \(b_5=b_{13}=1\).
Here \(p-m_p^2\) is \(4\) and \(12\), respectively, with no odd
square factor, and \eqref{eq:integral} again gives
\(\tr(F_5F_{13}^{-1})=18/13\).
This construction supplies an integral choice of comparison; it
does not identify the lattices as rings, or choose a Tate basis.
In particular \([-1]\) acts trivially by conjugation on an elliptic
curve's endomorphism ring and by negation on its Tate module, so
the identification by a cyclic vector is not functorial for the
unmarked elliptic curve.

\end{document}